\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,booktabs,tikz,hyperref}
\hypersetup{hidelinks}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\author{Pragyaan Gaur}
\address{Department of Physics, National Institute of Technology Agartala, Jirania, Agartala, Tripura 799046, India}
\email{pragyaangaur12@gmail.com}
\date{16 December 2026}
\begin{document}
\emergencystretch=3em
\title[Sharp orders for even polygons]{Sharp remainder orders for minimum convex hulls of connected regular even polygons}
\begin{abstract}
For every fixed even $k\ge8$ we obtain the order of the
remainder after the leading area term for the minimum convex
hull of $n$ regular $k$-gons connected along whole sides.
For paths forbidding further contacts the exponent is
$d/(2d-1)$, with $d=\varphi(k)/2$. Allowing arbitrary extra
contacts changes the exponent to $1/2$ exactly when $k/2$
is divisible by three or has at least two distinct prime
divisors. In those cases a smaller order than the path
remainder requires linearly many extra contacts. The proof
combines triangulation, cancellation on a plane dual tree,
and the norm in a real cyclotomic field.
\end{abstract}
\maketitle

\section{Two minima and a contact estimate}
Let the cells have apothem $1/2$ and disjoint interiors,
with connected graph of common whole sides as in the
minimum problem of \cite[II.11(6)]{K}.
Since $k$ is even, all cells are translates.
Let $H_k(n)$ be the minimum area of the convex hull of
$n$ cells. For $H_k^p(n)$ require a path of whole-side
contacts and disjointness, including boundaries, for
nonconsecutive pairs. Put
\[
 \phi=2\pi/k,\, \theta=\phi\,\operatorname{round}(k/6),
 \, D=\frac{1-\tfrac12\cos\theta}{\sin\theta},\,
 d=\varphi(k)/2,\, \gamma=\frac{d}{2d-1}
\]
with $\varphi$ Euler's function. Here $d\ge2$.
Constants may depend on $k$.
\begin{theorem}\label{main}
For fixed even $k\ge8$ as $n\to\infty$,
\begin{align*}
 H_k^p(n)-Dn&=\Theta(n^\gamma),\\
 H_k(n)-Dn&=
 \begin{cases}
 \Theta(n^\gamma)& k/2=p^a,\quad p\text{ prime},\ p\ne3,\\
 \Theta(\sqrt n)&\text{otherwise}.
 \end{cases}
\end{align*}
\end{theorem}
For example at $k=12$ the exponents are $2/3$ and $1/2$,
at $k=14$ both are $3/5$, and at $k=20$ they are $4/7$
and $1/2$. To express areas in cells divide by
$(k/4)\tan(\pi/k)$. Exact finite minima and all equality
cases are stronger questions.

In an arbitrary configuration fix any spanning tree of
whole-side steps. Let $s$ count touching pairs outside the
tree, including partial contacts and point contacts.
For hull area $V$ put $T=V-Dn+1$.
\begin{theorem}\label{contacts}
One has
\[
                 n=O(T^{2-1/d}+s).
\]
When $k/2$ is a prime power as in the first case of
Theorem~\ref{main}, the term $s$ can be omitted.
\end{theorem}
In particular $s=o(n)$ never improves the exponent for
paths. Theorem~\ref{main} follows from Theorem~\ref{contacts}
and the upper estimates and ordinary square root cases of
\cite{Even}. We prove the contact estimate by extending
the octagon method of \cite{Tri,Dual}. We give the changes
in detail, especially when three steps can form a triangle.

\section{Triangulation}
Orient the side normals at multiples of $\phi$. Write
$B$ for twice the cell centred at the origin. Thus
centre distances are at least one in its norm.
Its upper boundary on $[-1,1]$ is
\[
 f(x)=\min_{a=\phi,2\phi,\ldots,\pi-\phi}
                    \frac{1-x\cos a}{\sin a}.
\]
By \cite[Section 2]{Even}, $D=f(1/2)<0.92$ is the least
determinant of an admissible lattice for $B$. At equality
there are three contact pairs. Indeed the normalized
basis $(1,t),(x,y)$ of that proof has $0<x<1$ at equality
and both inequalities $y\ge f(x)$, $y-t\ge f(1-x)$
are tight by their positive weights. The scaling to make
the first vector a contact must also be trivial.
By the perimeter estimate there, for the centre hull $P$
of perimeter $p$,
\[
      V\ge D(n-1)+|B/2|+(1-D)p/2,\qquad 1+p=O(T).
\]
In particular $T$ is bounded below by a positive constant.

\begin{lemma}\label{tri}
There are $2n-O(T)$ acute triangles on original sites in
a limiting triangulation containing the tree. Each tree edge
has two incident triangles before exclusions. Only $O(T)$
triangles are excluded, and the retained doubled areas $A$
satisfy $A\ge D$ and $\sum(A-D)=O(T)$. We may require
$A-D\le\delta$ for any fixed $\delta>0$.
\end{lemma}
\begin{proof}
Use the buffer and limiting triangulation of \cite[Section 3]{Tri}.
For clarity the closed four-neighbourhood of $P$ is saturated
with unit-separated sites in the norm of $B$. Only $O(T)$
new sites fit by Oler's inequality, since
$|P|\le Dn+T$ and the neighbourhood adds $O(1+p)$ area.
Approximate the norm by the $\ell^{2m}$ norms of the $k/2$
unoriented normal projections, perturb to general position
and pass to a fixed triangulation along a subsequence
\cite[Section 3]{S}. As in \cite{Tri}, the midpoint test
keeps every tree edge, and every triangle at an original
vertex has an empty limiting witness $R B$ up to translation,
$0<R\le1$. These arguments use only $\sec(\pi/k)<1.09$,
strict covering of the buffer and facets of length less
than one. The original vertices are interior and only $O(T)$
triangles involve new sites by planarity and bounded lengths
of mixed edges.

Here are the local area checks for the new ball.
Generate a lattice by the vectors from the largest angle
of a witnessed triangle. For a nonobtuse triangle it is
admissible by the projection proof of \cite{Tri}, since
the angle is at least $\pi/3$ and the circumradius of $B$
is below $1.09$. For an obtuse vertex $Z=(R,h)$ in
coordinates about the witness centre with a supporting
normal horizontal, write the vectors to $X,Y$ as
$(-u,y),(-v,-w)$, where $u,v\ge0$ and $y,w>0$.
If $u+v<1$, separation and the witness imply
\[
 f(u)+f(v)\le y+w\le R f(1-u/R)+R f(1-v/R)
                       \le f(1-u)+f(1-v).
\]
The last inequality follows term by term from
$R(1-\cos a)+u\cos a\le 1-\cos a+u\cos a$ and is strict
for $R<1$. But $f$ is even and concave, hence nonincreasing
on $[0,1]$, and strictly decreasing from $1/2$ onwards
since the active line there has slope $-\cot\theta<0$.
At least one of $1-u,1-v$ exceeds $1/2$, giving a contradiction.
Thus $u+v\ge1$. Positive combinations using both vectors
clear the interior by horizontal projection, and opposite
signs give length at least $\sqrt2$. This proves admissibility
and $A\ge D$.

At obtuse equality three contact pairs force $u+v=1$.
Neither parameter vanishes, since a vertical side would
then give determinant at least one. Thus the only possible
contacts up to sign are the two vectors and their sum.
The displayed boundary bounds are equalities, so $R=1$
and $h+y=f(1-u)=w$. Hence $X+Y=Z$.
The opposite neighbour across $XY$ cannot also attain $D$.
Indeed $l=|X-Y|>\sqrt2$, so its opposite vertex has foot
on the segment as an obtuse angle at either endpoint
would require $XY$ to be a contact. The two heights are
$D/l<0.66$, and the opposite vertex lies on the parallel
through the origin because the midpoint is $Z/2$. Each
endpoint is more than $0.75$ from the foot by separation,
so this vertex has Euclidean norm at most
$|Z|/2+l/2-0.75<1$, violating emptiness.

By compactness this excludes simultaneous sufficiently
small surplus, as a right angle already gives $A\ge1$.
Euler's formula gives $2n+O(T)$ all-original triangles.
Their doubled areas sum to at most $2|P|$, hence their
total surplus is $O(T)$. Delete those exceeding the chosen
small cutoff and the nonacute ones, charging the latter
to neighbours as in \cite{Tri}. This proves the lemma.
\end{proof}

\section{Closing ideal triangles}
Choose the cutoff in Lemma~\ref{tri} sufficiently small
depending on $k$. We select triangles and assign to each
oriented side $w$ an ideal vector $w^0$ from a fixed finite
set. Tree edges have $w^0=w$. The other edges of selected
triangles will be called cross edges. Put $e(w)=w-w^0$.

First consider a triangle with a tree base, oriented from
$(0,0)$ to $(1,0)$ with the apex above. By acuteness the
apex is $(1/2+u,D+v)$ with $|u|<1/2$ and $v=A-D$.
Then
\[
             D+v\ge f(1/2-|u|),\qquad v\ge |u|\cot\theta .
\]
Indeed $f$ is strictly decreasing near $1/2$ and agrees
there with the line of angle $\theta$ by the strict
comparison in \cite[Section 2]{Even}. Thus small $v$
first forces small $|u|$ and then gives the second
inequality. The ideal apex is $(1/2,D)$.

If $6\nmid k$, such a triangle cannot have two tree edges.
Their angle $a$ would be strictly between $\pi/3$ and
$\pi/2$ by separation and the mesh. But
\[
 \sin a-D\ge
 \sin a-\frac{1-\tfrac12\cos a}{\sin a}
       =\frac{\cos a(1/2-\cos a)}{\sin a}>0
\]
with a fixed gap on the finite mesh. Counting tree
incidences gives $2n-O(T)$ triangles with one tree edge.
Select just these.

If $6\mid k$, select \emph{all} the triangles of
Lemma~\ref{tri}. Now $D=\sqrt3/2$, and the ideal
triangles are equilateral with sides in mesh directions.
To see this even without a tree edge, let $l_1,l_2$ be
the lengths adjacent to the largest angle $\alpha$.
Since $l_i\ge1$ and $\pi/3\le\alpha<\pi/2$,
\[
       l_1l_2\sin\alpha=D+v
 \quad\Longrightarrow\quad
       l_i=1+O(v),\quad \alpha=\pi/3+O(v).
\]
The cosine law gives the same length estimate for the
third side. Separation forces each side of length $l$
to make angle at most $\arccos(1/l)$ with a nearest
normal. Thus for sufficiently small cutoff rounding to
the nearest normal produces a closed equilateral triangle,
since the directions approach mutual separations of
$2\pi/3$ in boundary order and the mesh contains those
rotations. This agrees with the tree-base prescription.
The estimate on direction is only of square root order
on triangles without a tree edge. We will remove their
edges before using a bound on the sum of errors.

In either case the assignments are consistent on shared
edges and reverse under reversal. Indeed the ideal vectors
come from a fixed finite set, and deviations can be made
smaller than one third of its minimum separation between
distinct elements. Each selected triangle closes ideally,
so its boundary sum of errors is zero.

Take the plane graph consisting of the tree and all
cross edges. As in \cite{Tri}, the selected triangles are
faces since their edges have length below two and their
witnesses are empty. Euler's formula leaves only $O(T)$
other boundary occurrences. All edges have bounded length.

\section{Removing exceptional edges}
Write $s'=s$ except that we use $s'=0$ if $k/2$ is a
prime power with prime different from three.
There are at most $s'$ cross edges with $e=0$. Indeed
each ideal cross edge is on $\partial B$ and so gives a
touching pair when exact. In the prime power case the
ideal stagger $1/2+\mathrm iD$ is outside
$\mathbb Z[\exp(\mathrm i\phi)]$ by \cite[Section 6]{Even},
as are its symmetries. All differences of actual sites
lie in this ring by the tree.

Only $O(T+s')$ selected triangles have other than one
tree edge. This needs proof only for $6\mid k$.
Two tree edges require angle $\pi/3$ by the same finite
gap argument used above. The third side is then an exact
cross edge. Hence at most $2s'$ triangles have two tree
edges, and none have three. The sum of numbers of tree
edges in selected triangles is $2n+O(T)$, so at most
$O(T+s')$ triangles have none.

For $0<h\le1$, delete every cross edge with zero error,
every cross edge incident to a selected triangle without
a tree edge, and every cross edge with $|e|>h$.
The total number removed is
\[
                          O(T/h+s').
\]
Indeed the first two rules have cost $O(T+s')$, and
every remaining candidate edge receives its estimate
$|e|\le v/\cos\theta$ from a triangle with one tree edge.
Their errors sum in magnitude to $O(T)$ by Lemma~\ref{tri}.
This order of removal avoids using a linear directional
estimate on triangles with no tree edges.

\section{Algebraic cost and progress}
For completeness we give the dual argument of \cite{Dual}
in the form needed here. The cross edges form a tree in
the plane dual on all faces including the outside face.
Deleting them leaves the primal spanning tree and one
face, so they connect the dual and have the required
count by Euler's formula. Our deletions contract dual
edges, leaving a tree again.

For a face $F$ now present, let $m(F)$ count the boundary
occurrences of original unselected faces merged into it.
We have $\sum_F m(F)=O(T)$. Orient boundary walks with the
face to the left. The sum
\[
                 q(F)=\sum_{\partial F}e(w)
\]
equals the sum of charges of all original faces merged
into $F$, since opposite traversals cancel. The selected
triangles contribute zero, including those with no tree
edges. Thus $q(F)$ is a sum of only $m(F)$ negated ideal
vectors, since each original boundary walk closes.

Both coordinates of any ideal vector, with the vertical
coordinate divided by $\sin\phi$, belong to the degree
$d$ field $L=\mathbb Q(\cos\phi)$. Indeed
$\cos(j\phi)$ and $\sin(j\phi)/\sin\phi$ are polynomials
in $\cos\phi$ for integer $j$, and $D/\sin\phi\in L$
by $\sin^2\phi\in L$. These coordinates are preserved
in $L$ by rotations through $\phi$ and reflection
about the horizontal axis. A fixed positive integer
clears all denominators to algebraic integers.

If $F$ has dual degree at most two and $q(F)\ne0$, then
$|q(F)|\le2h$ by the surviving cross edges. Choose a
nonzero scaled coordinate and clear denominators as
above. Its other $d-1$ conjugates are $O(m(F))$ by
finiteness of the ideal set. Its absolute field norm
is a positive integer, so
\[
       1\le C h\, m(F)^{d-1}.
\]
Consequently there are $O(T h^{1/(d-1)})$ such faces.
Every leaf is among them since no surviving cross edge
has zero error. The number of branching vertices is
at most the number of leaves. Suppressing all uncharged
degree-two vertices therefore leaves
$O(1+T h^{1/(d-1)})$ chains, allowing also the trivial
one-vertex tree.

On each chain orient crossed edges so the passage goes
from left face to right face. At every internal node
the incoming and outgoing errors agree by zero charge.
Call their common value $e\ne0$. Project the sequence
of crossed edge midpoints onto the clockwise quarter
turn of $e/|e|$. Each surviving selected triangle is
an internal node with one tree edge, since triangles
with zero or two tree edges lost a cross edge. At such
a node the projected increment is
\[
       \frac{v}{2\sqrt{u^2+v^2}}\ge\frac{\cos\theta}{2}.
\]
Indeed in the tree-base coordinates a left-to-right
passage crosses two vectors pointing towards the apex,
with error $(u,v)$ and midpoint displacement $(1/2,0)$.
The reverse passage negates both vectors.

The other faces have combined boundary length
$O(T/h+s')$ by adding the original exceptional lengths
and the perimeters of triangles touched by deletions.
Each midpoint displacement there is bounded by its
face walk length. Each chain has total projected
displacement at most $\operatorname{diam} P=O(T)$.
Summing and allowing for the $O(T/h+s')$ lost triangles,
\[
 n=O\left(T+T^2 h^{1/(d-1)}+T/h+s'\right).
\]
For $T\ge1$ set $h=T^{-(d-1)/d}$. For $T<1$ take
$h=1$ and use the positive lower bound on $T$.
This proves Theorem~\ref{contacts}.

The file \texttt{Item21EvenRem.lean} checks supporting
cap and projection inequalities, removal of zero summands,
the power comparison for the norm estimate, summation
and optimization. The geometry, tree construction, field
argument and theorems as a whole are written proofs.

\end{document}